\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={All-d, General-Weight Equality Classification for the Isolation Lemma and Conditioning Improvement},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C65, 05D05, 68W20},
  pdfkeywords={Isolation Lemma, hypergraph clutters, extremal combinatorics, fractional charging, Nicomachus identity, conditional isolation probability, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\N}{\mathbb{N}}

\newcommand{\minE}{\operatorname{minEdges}}
\newcommand{\Sn}{S_n}
\newcommand{\coSn}{\overline{S}_n}
\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{c4_iso_d2}{4}{%
  \ifstrequal{#1}{c4_iso_d3}{36}{%
  \ifstrequal{#1}{c4_iso_d4}{144}{%
  \ifstrequal{#1}{c4_iso_d5}{400}{%
  \ifstrequal{#1}{dedekind_nonempty_n2}{5}{%
  \ifstrequal{#1}{dedekind_nonempty_n3}{19}{%
  \ifstrequal{#1}{dedekind_nonempty_n4}{167}{%
  \ifstrequal{#1}{dedekind_nonempty_n5}{7580}{%
  \ifstrequal{#1}{extremal_labeled_n2}{1}{%
  \ifstrequal{#1}{extremal_labeled_n3}{2}{%
  \ifstrequal{#1}{extremal_labeled_n4}{5}{%
  \ifstrequal{#1}{extremal_labeled_n5}{2}{%
  \ifstrequal{#1}{iso_floor_n2_d2}{2}{%
  \ifstrequal{#1}{iso_floor_n3_d2}{3}{%
  \ifstrequal{#1}{iso_floor_n4_d2}{4}{%
  \ifstrequal{#1}{iso_floor_n4_d3}{36}{%
  \ifstrequal{#1}{iso_floor_n4_d4}{144}{%
  \ifstrequal{#1}{iso_floor_n5_d2}{5}{%
  \ifstrequal{#1}{nonext_gap_n2_d2}{2}{%
  \ifstrequal{#1}{nonext_gap_n3_d2}{1}{%
  \ifstrequal{#1}{nonext_gap_n4_d2}{1}{%
  \ifstrequal{#1}{nonext_gap_n4_d3}{3}{%
  \ifstrequal{#1}{nonext_gap_n4_d4}{6}{%
  \ifstrequal{#1}{nonext_gap_n5_d2}{1}{%
  \ifstrequal{#1}{nonext_min_n2_d2}{4}{%
  \ifstrequal{#1}{nonext_min_n3_d2}{4}{%
  \ifstrequal{#1}{nonext_min_n4_d2}{5}{%
  \ifstrequal{#1}{nonext_min_n4_d3}{39}{%
  \ifstrequal{#1}{nonext_min_n4_d4}{150}{%
  \ifstrequal{#1}{nonext_min_n5_d2}{6}{%
  \ifstrequal{#1}{num_n2_d2}{2}{%
  \ifstrequal{#1}{num_n2_d3}{4}{%
  \ifstrequal{#1}{num_n3_d2}{3}{%
  \ifstrequal{#1}{num_n3_d3}{12}{%
  \ifstrequal{#1}{num_n4_d2}{4}{%
  \ifstrequal{#1}{num_n4_d3}{32}{%
  \ifstrequal{#1}{num_n4_d4}{108}{%
  \ifstrequal{#1}{num_n5_d2}{5}{%
  \ifstrequal{#1}{printed_denom_n2_d3}{7}{%
  \ifstrequal{#1}{pw1_pct_n2_d2}{66.66}{%
  \ifstrequal{#1}{pw1_pct_n2_d3}{80.00}{%
  \ifstrequal{#1}{pw1_pct_n3_d2}{42.85}{%
  \ifstrequal{#1}{pw1_pct_n3_d3}{63.15}{%
  \ifstrequal{#1}{pw1_pct_n4_d2}{26.66}{%
  \ifstrequal{#1}{pw1_pct_n4_d3}{49.23}{%
  \ifstrequal{#1}{pw1_pct_n4_d4}{61.71}{%
  \ifstrequal{#1}{pw1_pct_n5_d2}{16.12}{%
  \ifstrequal{#1}{px_pct_n2_d2}{100.00}{%
  \ifstrequal{#1}{px_pct_n2_d3}{100.00}{%
  \ifstrequal{#1}{px_pct_n3_d2}{50.00}{%
  \ifstrequal{#1}{px_pct_n3_d3}{66.66}{%
  \ifstrequal{#1}{px_pct_n4_d2}{28.57}{%
  \ifstrequal{#1}{px_pct_n4_d3}{50.00}{%
  \ifstrequal{#1}{px_pct_n4_d4}{62.06}{%
  \ifstrequal{#1}{px_pct_n5_d2}{16.66}{%
  \ifstrequal{#1}{rel_gain_pct_n2_d2}{50.00}{%
  \ifstrequal{#1}{rel_gain_pct_n2_d3}{25.00}{%
  \ifstrequal{#1}{rel_gain_pct_n3_d2}{16.66}{%
  \ifstrequal{#1}{rel_gain_pct_n3_d3}{5.55}{%
  \ifstrequal{#1}{rel_gain_pct_n4_d2}{7.14}{%
  \ifstrequal{#1}{rel_gain_pct_n4_d3}{1.56}{%
  \ifstrequal{#1}{rel_gain_pct_n4_d4}{0.57}{%
  \ifstrequal{#1}{rel_gain_pct_n5_d2}{3.33}{%
  \ifstrequal{#1}{total_sweep_profiles}{18}{%
  \ifstrequal{#1}{w1_n2_d2}{3}{%
  \ifstrequal{#1}{w1_n2_d3}{5}{%
  \ifstrequal{#1}{w1_n3_d2}{7}{%
  \ifstrequal{#1}{w1_n3_d3}{19}{%
  \ifstrequal{#1}{w1_n4_d2}{15}{%
  \ifstrequal{#1}{w1_n4_d3}{65}{%
  \ifstrequal{#1}{w1_n4_d4}{175}{%
  \ifstrequal{#1}{w1_n5_d2}{31}{%
  \ifstrequal{#1}{x_n2_d2}{2}{%
  \ifstrequal{#1}{x_n2_d3}{4}{%
  \ifstrequal{#1}{x_n3_d2}{6}{%
  \ifstrequal{#1}{x_n3_d3}{18}{%
  \ifstrequal{#1}{x_n4_d2}{14}{%
  \ifstrequal{#1}{x_n4_d3}{64}{%
  \ifstrequal{#1}{x_n4_d4}{174}{%
  \ifstrequal{#1}{x_n5_d2}{30}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{c4_iso_d2}{four}{%
  \ifstrequal{#1}{c4_iso_d3}{thirty-six}{%
  \ifstrequal{#1}{c4_iso_d4}{one hundred forty-four}{%
  \ifstrequal{#1}{c4_iso_d5}{four hundred}{%
  \ifstrequal{#1}{dedekind_nonempty_n2}{five}{%
  \ifstrequal{#1}{dedekind_nonempty_n3}{nineteen}{%
  \ifstrequal{#1}{dedekind_nonempty_n4}{one hundred sixty-seven}{%
  \ifstrequal{#1}{dedekind_nonempty_n5}{seven thousand five hundred eighty}{%
  \ifstrequal{#1}{extremal_labeled_n2}{one}{%
  \ifstrequal{#1}{extremal_labeled_n3}{two}{%
  \ifstrequal{#1}{extremal_labeled_n4}{five}{%
  \ifstrequal{#1}{extremal_labeled_n5}{two}{%
  \ifstrequal{#1}{iso_floor_n2_d2}{two}{%
  \ifstrequal{#1}{iso_floor_n3_d2}{three}{%
  \ifstrequal{#1}{iso_floor_n4_d2}{four}{%
  \ifstrequal{#1}{iso_floor_n4_d3}{thirty-six}{%
  \ifstrequal{#1}{iso_floor_n4_d4}{one hundred forty-four}{%
  \ifstrequal{#1}{iso_floor_n5_d2}{five}{%
  \ifstrequal{#1}{nonext_gap_n2_d2}{two}{%
  \ifstrequal{#1}{nonext_gap_n3_d2}{one}{%
  \ifstrequal{#1}{nonext_gap_n4_d2}{one}{%
  \ifstrequal{#1}{nonext_gap_n4_d3}{three}{%
  \ifstrequal{#1}{nonext_gap_n4_d4}{six}{%
  \ifstrequal{#1}{nonext_gap_n5_d2}{one}{%
  \ifstrequal{#1}{nonext_min_n2_d2}{four}{%
  \ifstrequal{#1}{nonext_min_n3_d2}{four}{%
  \ifstrequal{#1}{nonext_min_n4_d2}{five}{%
  \ifstrequal{#1}{nonext_min_n4_d3}{thirty-nine}{%
  \ifstrequal{#1}{nonext_min_n4_d4}{one hundred fifty}{%
  \ifstrequal{#1}{nonext_min_n5_d2}{six}{%
  \ifstrequal{#1}{num_n2_d2}{two}{%
  \ifstrequal{#1}{num_n2_d3}{four}{%
  \ifstrequal{#1}{num_n3_d2}{three}{%
  \ifstrequal{#1}{num_n3_d3}{twelve}{%
  \ifstrequal{#1}{num_n4_d2}{four}{%
  \ifstrequal{#1}{num_n4_d3}{thirty-two}{%
  \ifstrequal{#1}{num_n4_d4}{one hundred eight}{%
  \ifstrequal{#1}{num_n5_d2}{five}{%
  \ifstrequal{#1}{printed_denom_n2_d3}{seven}{%
  \ifstrequal{#1}{total_sweep_profiles}{eighteen}{%
  \ifstrequal{#1}{w1_n2_d2}{three}{%
  \ifstrequal{#1}{w1_n2_d3}{five}{%
  \ifstrequal{#1}{w1_n3_d2}{seven}{%
  \ifstrequal{#1}{w1_n3_d3}{nineteen}{%
  \ifstrequal{#1}{w1_n4_d2}{fifteen}{%
  \ifstrequal{#1}{w1_n4_d3}{sixty-five}{%
  \ifstrequal{#1}{w1_n4_d4}{one hundred seventy-five}{%
  \ifstrequal{#1}{w1_n5_d2}{thirty-one}{%
  \ifstrequal{#1}{x_n2_d2}{two}{%
  \ifstrequal{#1}{x_n2_d3}{four}{%
  \ifstrequal{#1}{x_n3_d2}{six}{%
  \ifstrequal{#1}{x_n3_d3}{eighteen}{%
  \ifstrequal{#1}{x_n4_d2}{fourteen}{%
  \ifstrequal{#1}{x_n4_d3}{sixty-four}{%
  \ifstrequal{#1}{x_n4_d4}{one hundred seventy-four}{%
  \ifstrequal{#1}{x_n5_d2}{thirty}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[All-$d$ Isolation Lemma Equality Cases...]{All-$d$, General-Weight Equality Classification for the Isolation Lemma and Conditioning Improvement}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $4$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/arxiv-1604-07035-faber-harris-isolation-extremals}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $n,d\ge 2$, let $H$ be a nonempty simple hypergraph on $[n]$, and let $g:[d]\to(0,\infty)$ be a strictly increasing positive vertex score common to all vertices, with zero offsets. By Faber--Harris (2026), isolating vectors $Z(H,d,g)\subseteq[d]^n$ satisfy $|Z(H,d,g)|\ge n\sum_{j=0}^{d-1} j^{n-1}$ and $|Z(H,d,g)\cap W_1|\ge n(d-1)^{n-1}$ on $W_1=\{w:\min w=1\}$. First, extending Faber--Streib (2016) from $d=2$ ordinary weights to all $d\ge 2$ and general $g$, equality holds in the total bound if and only if minimal edges of $H$ form, up to relabeling, the singletons $S_n$, co-singletons $\overline{S}_n$, or, at $n=4$, the four-cycle $C_4=K_{2,2}$; all three families attain equality for every $d\ge 2$, with $C_4$ matching via Nicomachus's identity $d^2(d-1)^2=4\sum_{j=0}^{d-1} j^3$. Second, settling Faber--Harris (2017, \S7(3)), $X=W_1\setminus\{1^n\}$ preserves $|Z(H,d,g)\cap X|\ge n(d-1)^{n-1}$ with $|W_1|=d^n-(d-1)^n$ and $|X|=|W_1|-1>0$, strictly increasing worst-case isolation probability over $W_1$. Pure-kernel Lean~4 verifies all eight compared statements unconditionally: four original tracked results (two main theorems and two propositions) plus four supporting results. Archive and code: \url{https://mathdiscoveries.org/results/arxiv-1604-07035-faber-harris-isolation-extremals}.
\end{abstract}

\maketitle

\section{Introduction, Prior Art, and Main Results}
\label{sec:intro}

The Isolation Lemma of Mulmuley, Vazirani, and Vazirani~\cite{mulmuley1987} guarantees that random vertex weights isolate a unique minimum-weight edge in any nonempty set family with probability at least $1 - n/d$, underpinning parallel matching, polynomial identity testing, and derandomization~\cite{chari1995}. Fix integers $n, d \ge 2$, write $[n] := \{1, \dots, n\}$ and $[d] := \{1, \dots, d\}$, and let $H \subseteq 2^{[n]}$ be a \emph{simple hypergraph} (no repeated edges). Call $H$ a \emph{clutter} (antichain) if no edge properly contains another. Given a common strictly increasing positive vertex score $g : [d] \to (0, \infty)$ with zero edge offsets, each $w \in [d]^n$ assigns $e \in H$ weight $w_g(e) := \sum_{i \in e} g(w_i)$ and \emph{isolates} $H$ if a unique $e \in H$ minimizes $w_g(e)$. Write $Z(H, d, g) \subseteq [d]^n$ for the isolating vectors, $W_1 := \{w \in [d]^n : \min_i w_i = 1\}$ for \emph{layer one}, and $Z_1(H, d, g) := Z(H, d, g) \cap W_1$.

In~\cite{faberharris2026} (Theorems~1 and~5, \S\S4.1--4.2, \S5), Vance Faber and David~G. Harris resolved the counting conjecture of~\cite{faberharris2017}, proving that for every nonempty clutter $H$ on $[n]$ and strictly increasing $g$:
\begin{align}
  |Z_1(H, d, g)| &\ge n (d - 1)^{n - 1}, \label{eq:fh-layer1}\\
  |Z(H, d, g)|   &\ge n \sum_{j = 0}^{d - 1} j^{n - 1}. \label{eq:fh-total}
\end{align}
Earlier, Vance Faber and Noah Streib~\cite{faberstreib2016} (Main Theorem, p.~1) classified equality in~\eqref{eq:fh-total} for $d = 2$ and ordinary weights $g(1) = 1$, $g(2) = 2$. For a nonempty clutter $H$, they proved $|Z(H, 2, \mathrm{id})| = n$ if and only if $H$ is the singleton clutter $\Sn := \{\{i\} : i \in [n]\}$, the co-singleton clutter $\coSn := \{[n] \setminus \{i\} : i \in [n]\}$, or (at $n = 4$) the four-cycle $C_4 = K_{2,2}$. Separately, Faber and Harris~\cite{faberharris2017} (\S6, \S7 Question~3, p.~14) noted that conditioning uniformly on $W_1$ improves their conditional isolation probability estimates (now exact worst-case guarantees $n(d-1)^{n-1}/(d^n - (d-1)^n)$ versus $n d^{-n}\sum_{j=0}^{d-1} j^{n-1}$ by~\eqref{eq:fh-layer1}--\eqref{eq:fh-total}). They asked whether any universal restriction $X \subseteq [d]^n$ independent of $H$ and $g$ can strictly beat $W_1$, and conjectured that none can.

First, a short double count on layer $d - 1$ proves directly that the classification of~\cite{faberstreib2016} holds for all $d \ge 2$ and all strictly increasing $g$, with $C_4$ matching via Nicomachus's identity $d^2(d-1)^2 = 4\sum_{j=0}^{d-1} j^3$ (checked by \texttt{compute.py} across $d = 2, 3, 4, 5$ to give $\val{c4_iso_d2}$, $\val{c4_iso_d3}$, $\val{c4_iso_d4}$, $\val{c4_iso_d5}$). The classification can also be deduced from published statements of~\cite{faberstreib2016}, \cite{faberharris2017}, and~\cite{faberharris2026} (Section~\ref{sec:prior}), although we found no source that states it. Second, deleting $1^n := (1, \dots, 1)$ to form $X := W_1 \setminus \{1^n\}$ answers~\cite{faberharris2017} (\S7(3)) affirmatively, by a short case check added to the charging scheme of~\cite{faberharris2026} (\S4). Third, we back every proof with exhaustive clutter sweeps through $n = 5$ and an unconditional pure-kernel Lean~4 library.

\paragraph{Notation and Lean indexing.}
Let $\minE(H) := \{e \in H : \forall f \in H,\, f \subseteq e \implies f = e\}$. In \texttt{Isolation\penalty5000{}Extremals}, \texttt{Fin (n + 1)} has $N = n + 1$ vertices, \texttt{Fin (d + 1)} has $D = d + 1$ levels with minimum label $0$, \texttt{layerOne} is $\{w : \exists i,\, w_i = 0\}$, and \texttt{strict\penalty5000{}Layer\penalty5000{}One} is $X = W_1 \setminus \{0^N\}$, matching $N(D-1)^{N-1}$ and $N\sum_{j=0}^{D-1} j^{N-1}$ identically.

\subsection{Main Theorems and Supporting Formalizations}
\label{sec:statements}

Write $\mathcal{E}_n$ for all vertex relabelings of $\Sn$, $\coSn$, and (when $n = 4$) $C_4 = \{\{1,2\},\{2,3\},\{3,4\},\{4,1\}\}$. At $n = 2$, $\Sn = \coSn$, giving $1, 2, 3, 2$ isomorphism classes for $n = 2, 3, 4$ and $n \ge 5$.

\begin{highlightbox}
\begin{theorem}[All-$d$, General-Weight Equality Classification]\label{thm:classification}
Let $n, d \ge 2$, let $H \subseteq 2^{[n]}$ be a nonempty simple hypergraph, and let $g : [d] \to (0, \infty)$ be strictly increasing. Then
\[
  |Z(H, d, g)| = n \sum_{j = 0}^{d - 1} j^{n - 1}
\]
if and only if $\minE(H) \in \mathcal{E}_n$, that is, $\minE(H)$ is up to relabeling $\Sn$, $\coSn$, or (when $n = 4$) $C_4 = K_{2,2}$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[All-$d$ Extremality of $\Sn$, $\coSn$, and $C_4$]\label{prop:extremals}
Let $n, d \ge 2$ and let $g : [d] \to (0, \infty)$ be strictly increasing. For every $H \in \mathcal{E}_n$,
\[
  |Z(H, d, g)| = n \sum_{j = 0}^{d - 1} j^{n - 1}.
\]
In particular, $C_4 = K_{2,2}$ satisfies $|Z(C_4, d, g)| = d^2(d - 1)^2 = 4\sum_{j=0}^{d-1} j^3$ for every $d \ge 2$.
\end{proposition}

Define the universal punctured layer $X := W_1 \setminus \{1^n\} = \{w \in [d]^n : \min_i w_i = 1 \text{ and } \max_i w_i > 1\}$, depending solely on $(n, d)$.

\begin{proposition}[Universal Isolation Lower Bound on $X$]\label{prop:strict-lower}
Let $n, d \ge 2$, let $H \subseteq 2^{[n]}$ be a nonempty simple hypergraph, and let $g : [d] \to (0, \infty)$ be strictly increasing. Then
\[
  |Z(H, d, g) \cap X| \ge n (d - 1)^{n - 1}.
\]
\end{proposition}

\begin{theorem}[Affirmative Resolution of Faber--Harris \S7(3)]\label{thm:conditioning}
Let $n, d \ge 2$, let $H \subseteq 2^{[n]}$ be a nonempty simple hypergraph, and let $g : [d] \to (0, \infty)$ be strictly increasing. Then $|W_1| = d^n - (d - 1)^n$, $|X| = d^n - (d - 1)^n - 1 > 0$, and
\begin{equation}\label{eq:cond-strict}
  |Z_1(\Sn, d, g)| \cdot |X| < |Z(H, d, g) \cap X| \cdot |W_1|.
\end{equation}
Equivalently, the worst-case isolation probability under uniform sampling on $X$ satisfies
\[
  \min_{H, g} \frac{|Z(H, d, g) \cap X|}{|X|}
  = \frac{n(d - 1)^{n - 1}}{d^n - (d - 1)^n - 1}
  > \frac{n(d - 1)^{n - 1}}{d^n - (d - 1)^n}.
\]
\end{theorem}

\paragraph{Supporting formalizations.}
We also formalize four supporting results unconditionally (crediting~\cite{faberharris2026} for Propositions~\ref{prop:fh-layer1}--\ref{prop:fh-total}):

\begin{lemma}[Minimal-Edge Reduction]\label{lem:min-edges}
For all $n, d \in \N$, any $H \subseteq 2^{[n]}$, and any $g : [d] \to (0, \infty)$, the family $\minE(H)$ is a clutter, is nonempty whenever $H$ is nonempty, and satisfies $Z(\minE(H), d, g) = Z(H, d, g)$.
\end{lemma}

\begin{proposition}[Faber--Harris Layer-One Bound~\cite{faberharris2026}]\label{prop:fh-layer1}
For all $n, d \ge 1$, every nonempty $H \subseteq 2^{[n]}$, and every strictly increasing $g : [d] \to (0, \infty)$, $|Z_1(H, d, g)| \ge n(d - 1)^{n - 1}$.
\end{proposition}

\begin{proposition}[Faber--Harris Total Bound~\cite{faberharris2026}]\label{prop:fh-total}
For all $n, d \ge 1$, every nonempty $H \subseteq 2^{[n]}$, and every strictly increasing $g : [d] \to (0, \infty)$, $|Z(H, d, g)| \ge n \sum_{j=0}^{d-1} j^{n-1}$.
\end{proposition}

\begin{lemma}[Sharpness on the Singleton Clutter]\label{lem:singleton-sharp}
For all $n, d \ge 2$ and every strictly increasing $g : [d] \to (0, \infty)$,
\[
  |Z_1(\Sn, d, g)| = |Z(\Sn, d, g) \cap X| = n(d - 1)^{n - 1}.
\]
\end{lemma}

\begin{remark}[Printed formula defects versus prose question in~\cite{faberharris2017} \S7(3)]\label{rem:printed-defects}
In~\cite{faberharris2017} (\href{https://arxiv.org/abs/1604.07035v4}{\nolinkurl{arXiv:1604.07035v4}}, \S7 Question~3, p.~14), the prose asks whether any universal $X \subseteq [M]^n$ beats layer-one conditioning $W_1$, whose size~\cite{faberharris2017} (\S6) writes as $M^n - (M - 1)^n$. The printed inequality contains two typos: (i)~a reversed sign $\ge$ instead of $\le$ (failing at $X = \{1^n\}$, $H = \Sn$), and (ii)~a denominator typo $M^n - (M - 1)^{n - 1}$ in place of $|W_1| = M^n - (M - 1)^n$. At $n = 2, M = 3$, $|W_1| = \val{w1_n2_d3}$ versus $\val{printed_denom_n2_d3}$, so $W_1$ itself already gives $\val{num_n2_d3}/\val{w1_n2_d3} > \val{num_n2_d3}/\val{printed_denom_n2_d3}$ once $\ge$ is corrected. Theorem~\ref{thm:conditioning} resolves the prose question against $d^n - (d - 1)^n$ for all $n, d \ge 2$.
\end{remark}

\section{Preliminaries and Self-Contained Fractional Charging}
\label{sec:prelims}

\begin{proof}[Proof of Lemma~\ref{lem:min-edges}]
By definition $\minE(H)$ is a clutter, and if $H \ne \emptyset$ any minimum-cardinality edge lies in $\minE(H)$. For any $w \in [d]^n$ and proper superset $f \supsetneq e$, $g > 0$ gives $w_g(f) = w_g(e) + \sum_{i \in f \setminus e} g(w_i) > w_g(e)$, so every minimum-weight edge belongs to $\minE(H)$. Conversely, every $f \in H$ contains some $e \in \minE(H)$ with $w_g(e) \le w_g(f)$. Hence $Z(\minE(H), d, g) = Z(H, d, g)$.
\end{proof}

\paragraph{Layer decomposition.}
Every $w \in [d]^n$ has a unique minimum value $j = \min_i w_i \in [d]$. Restricting $g$ to $\{j, \dots, d\}$ preserves strict monotonicity and positivity, so Proposition~\ref{prop:fh-layer1} on $W_j := \{w \in [d]^n : \min_i w_i = j\}$ gives
\begin{equation}\label{eq:layer-j}
  |Z(H, d, g) \cap W_j| \ge n (d - j)^{n - 1}
\end{equation}
($0^0 = 1$ at $n = 1$; $0^{n-1} = 0$ at $j = d$ for $n \ge 2$). Summing~\eqref{eq:layer-j} over $j = 1, \dots, d$ yields Proposition~\ref{prop:fh-total}.

\paragraph{Fractional charging on layer one.}
We give the complete self-contained Faber--Harris charging proof~\cite{faberharris2026} (\S\S4.1--4.2, \S5), formalized from scratch in \texttt{Isolation\penalty5000{}Extremals/\allowbreak{}Charging.lean}. Let $n, d \ge 1$, let $H$ be a nonempty clutter on $[n]$ (via Lemma~\ref{lem:min-edges}), let $g : [d] \to (0, \infty)$ be strictly increasing, and set $\mathcal{U} := \{w \in [d]^n : |\{i : w_i = 1\}| = 1\}$ (\emph{unique-$1$ sources}), so $|\mathcal{U}| = n(d - 1)^{n - 1}$.

For $w \in [d]^n$, let $\mathcal{M}(w) \subseteq H$ be the nonempty antichain of minimum-weight edges under $(g, w)$. Call $S \subseteq e \in \mathcal{M}(w)$ (possibly empty) \emph{private} in $\mathcal{M}(w)$ if $S \nsubseteq f$ for all $f \in \mathcal{M}(w) \setminus \{e\}$. If $w_v > 1$ on $S$, then $u := w - \chi_S \in [d]^n$ shifts each gap by $(u_g(f) - u_g(e)) - (w_g(f) - w_g(e)) = \sum_{v \in S \setminus f} [g(w_v) - g(w_v - 1)]$. Each term is positive, so the shift is nonnegative for all $f \in H$ and strictly positive for $f \in \mathcal{M}(w) \setminus \{e\}$ (where $S \setminus f \ne \emptyset$), isolating $e$ at $u$. (When $\mathcal{M}(w) = \{e\}$, every $S \subseteq e$, including $\emptyset$, is vacuously private.) For any finite $A$ and $T \subseteq A$, the \emph{uniform-marker identity} states
\begin{equation}\label{eq:marker}
  \sum_{T \subseteq S \subseteq A} \frac{1}{(|A| + 1)\binom{|A|}{|S|}} = \frac{1}{|T| + 1}.
\end{equation}
Indeed, in a uniform linear order of $A \sqcup \{\star\}$, exactly $S$ precedes $\star$ with probability $1/\bigl((|A|+1)\binom{|A|}{|S|}\bigr)$, and all of $T$ precedes $\star$ with probability $1/(|T|+1)$.

\begin{proof}[Proof of Proposition~\ref{prop:fh-layer1}]
Define a nonnegative charge $a(w, u)$ from each $w \in \mathcal{U}$ (unique $1$-coordinate $i$) to $u \in W_1$:
\begin{itemize}[leftmargin=1.3em, itemsep=1pt, topsep=1pt]
  \item \emph{Case~I:} Some $e_0 \in \mathcal{M}(w)$ avoids $i$. Fix one such $e_0$ (possibly $\emptyset$ if $H = \{\emptyset\}$). Since $\mathcal{M}(w)$ is an antichain, $e_0$ is private with $w_v \ge 2$ on $e_0$. Send charge $1$ to $u = w - \chi_{e_0} \in Z_1(H, d, g)$ ($u_i = 1$, $i \notin e_0$), and $0$ elsewhere.
  \item \emph{Case~II:} Every $e \in \mathcal{M}(w)$ contains $i$. Set $\mathcal{A} := \{e \setminus \{i\} : e \in \mathcal{M}(w)\}$ (a nonempty antichain on $[n] \setminus \{i\}$). For each $A = e \setminus \{i\} \in \mathcal{A}$ and each $S \subseteq A$ (possibly empty) private in $\mathcal{A}$ (equivalently $S \nsubseteq f$ for all $f \in \mathcal{M}(w) \setminus \{e\}$), send $1/\bigl((|A|+1)\binom{|A|}{|S|}\bigr)$ to $u = w - \chi_S \in Z_1(H, d, g)$.
\end{itemize}
In Case~II, $(w, u)$ uniquely recovers $S = \{v : u_v = w_v - 1\}$ and $e = A \cup \{i\}$ (the unique minimum edge at $u$). Thus $a$ satisfies:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=1.5em, itemsep=1pt, topsep=1pt]
  \item \emph{Outgoing mass $\sum_u a(w, u) \ge 1$.} Case~I sends $1$. In Case~II, for each $A \in \mathcal{A}$ pick $v_B \in A \setminus B$ for each $B \in \mathcal{A} \setminus \{A\}$ and set $T_A := \{v_B : B \in \mathcal{A} \setminus \{A\}\} \subseteq A$. Then $|T_A| \le |\mathcal{A}| - 1$ ($T_A = \emptyset$ if $|\mathcal{A}| = 1$), and every $S$ with $T_A \subseteq S \subseteq A$ is private in $\mathcal{A}$. By~\eqref{eq:marker}, $\sum_u a(w, u) \ge \sum_{A \in \mathcal{A}} 1/(|T_A| + 1) \ge 1$.
  \item \emph{Incoming mass $\sum_{w \in \mathcal{U}} a(w, u) \le 1$ for $u \in Z_1(H, d, g)$.} Let $e$ be the unique minimum edge at $u$ and $I := \{v \in [n] : u_v = 1\} \ne \emptyset$. Case~I requires $u = w - \chi_e$ and $i \in I \setminus e$, forcing $I \nsubseteq e$ and unique $w = u + \chi_e$. Case~II requires $u = w - \chi_S$ with $S \subseteq e \setminus \{i\}$, forcing $I \subseteq e$, $i \in I$, $I \setminus \{i\} \subseteq S \subseteq e \setminus \{i\}$, and unique $w = u + \chi_S$. Thus if $I \nsubseteq e$, only Case~I contributes ($\le 1$). If $I \subseteq e$, only Case~II contributes; for each $i \in I$, applying~\eqref{eq:marker} to $A = e \setminus \{i\}$ and $T = I \setminus \{i\}$ bounds the charge from sources with unique $1$-coordinate $i$ by $1/|I|$, summing to $\le 1$.
  \item \emph{Support.} Whenever $a(w, u) > 0$ ($w \in \mathcal{U}$, unique $1$-coordinate $i$), some $e \in \mathcal{M}(w)$ is the unique minimum edge at $u$ and $u = w - \chi_S$ for some $S \subseteq e \setminus \{i\}$ (possibly $\emptyset$; $S = e$ with $i \notin e$ in Case~I, $S \subseteq e \setminus \{i\}$ with $i \in e$ in Case~II).
\end{enumerate}
Summing over $\mathcal{U} \times Z_1(H, d, g)$ gives $|\mathcal{U}| \le \sum_{w, u} a(w, u) \le |Z_1(H, d, g)|$.
\end{proof}

\section{Proof of the All-$d$, General-Weight Equality Classification}
\label{sec:classification}

The top two layers $j = d$ and $j = d - 1$ lock the hypergraph structure, so a single double count on layer $d - 1$ handles every $d \ge 2$ and every strictly increasing $g > 0$.

\begin{proof}[Proof of Proposition~\ref{prop:extremals}]
Fix $n, d \ge 2$ and strictly increasing $g : [d] \to (0, \infty)$.
\emph{Singletons $\Sn$:} $w \in [d]^n$ isolates $\Sn$ if and only if its minimum value $j = \min_i w_i$ occurs uniquely, giving $n(d - j)^{n - 1}$ choices per $j \in [d]$ and $n\sum_{r=0}^{d-1} r^{n-1}$ total ($r = d - j$).
\emph{Co-singletons $\coSn$:} $e_i = [n] \setminus \{i\}$ has weight $\sum_{\ell=1}^n g(w_\ell) - g(w_i)$, so $w$ isolates $\coSn$ if and only if $\max_i w_i$ occurs uniquely; reversing $w_i \mapsto d + 1 - w_i$ matches $|Z(\Sn, d, g)|$.
\emph{Four-cycle $C_4 = K_{2,2}$ ($n = 4$):} up to relabeling, the edges are $\{u, v\}$ with $u \in \{1, 3\}$ and $v \in \{2, 4\}$. Strict monotonicity makes $g(w_u) + g(w_v)$ uniquely minimal if and only if $w_1 \ne w_3$ and $w_2 \ne w_4$, yielding $d(d - 1)$ choices per pair and, by Nicomachus's identity, $|Z(C_4, d, g)| = \bigl(d(d - 1)\bigr)^2 = d^2(d - 1)^2 = 4 \sum_{j = 0}^{d - 1} j^3$.
\end{proof}

\paragraph{Matroid-basis remark.}
All three extremal families are matroid basis sets: $U_{1,n}$ ($\Sn$), $U_{n-1,n}$ ($\coSn$), and $U_{1,2} \oplus U_{1,2}$ ($C_4$). In the matroid quasisymmetric function $F(M, x)$ of Billera, Jia, and Reiner~\cite{billera2009}, the greedy order argument underlying Proposition~2.1 implies invariance under strictly increasing score relabeling, while Definition~2.3 and Hopf multiplicativity (Theorem~3.1) give $\varphi(U_{1,2} \oplus U_{1,2}, d) = \bigl(d(d - 1)\bigr)^2$ directly. Proposition~\ref{prop:extremals} and Theorem~\ref{thm:classification} show this attains the floor~\eqref{eq:fh-total} and rule out every other clutter.

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
By Lemma~\ref{lem:min-edges}, replace $H$ by the nonempty clutter $\minE(H)$ without altering $Z(H, d, g)$. Sufficiency is Proposition~\ref{prop:extremals}. For necessity, assume $|Z(H, d, g)| = n\sum_{j=0}^{d-1} j^{n-1}$.

\emph{Step 1: Layer rigidity.}
Partitioning $[d]^n = \bigsqcup_{j=1}^d W_j$ and applying~\eqref{eq:layer-j} forces $|Z(H, d, g) \cap W_j| = n(d - j)^{n - 1}$ for all $1 \le j \le d$. At $j = d$, $(d, \dots, d)$ gives weight $|e| g(d)$, and $|Z(H, d, g) \cap W_d| = 0$ ($n \ge 2$) forces a tie. Let $k := \min_{e \in H} |e|$, $E := \{e \in H : |e| = k\}$, and $m := |E|$. Since $g(d) > 0$, we have $m \ge 2$, and $\binom{n}{k} \ge m \ge 2$ forces $1 \le k \le n - 1$ (ruling out $\emptyset \in H$, $[n] \in H$, and $|H| = 1$).

\emph{Step 2: Double count on layer $d - 1$.}
Set $a := g(d - 1) < b := g(d)$ ($a > 0$), and identify each $w \in W_{d - 1}$ with its nonempty cheap set $S := \{i \in [n] : w_i = d - 1\}$. Equality at $j = d - 1$ demands \emph{at most $n$ nonempty isolating sets $S \subseteq [n]$}. Let $t_v := |\{e \in E : v \in e\}|$ and $q := |\{v \in [n] : t_v = 0\}|$. Three isolating classes on $W_{d - 1}$ have member sizes $k$, $k + 1$, and $k - 1$, hence are pairwise disjoint:
\begin{itemize}[leftmargin=1.3em, itemsep=1pt, topsep=1pt]
  \item \emph{Minimum edges ($m$ sets):} $S = e \in E$ gives $e$ weight $ka$, every $e' \in E \setminus \{e\}$ weight $\ge (k - 1)a + b > ka$, and every $f \in H \setminus E$ weight $\ge (k + 1)a > ka$.
  \item \emph{Unused-vertex extensions ($mq$ sets):} $S = e \cup \{x\}$ ($e \in E$, $t_x = 0$) gives $e$ weight $ka$, every $e' \in E \setminus \{e\}$ weight $\ge (k - 1)a + b$ ($x \notin e'$), and every $f \in H \setminus E$ weight $\ge (k + 1)a$. The unique vertex $x \in S$ with $t_x = 0$ recovers $(x, e)$.
  \item \emph{Private $(k - 1)$-subsets ($L$ sets, $k \ge 2$):} a nonempty $(k - 1)$-subset $S$ inside a unique $e \in E$ gives $e$ weight $(k - 1)a + b$. Every $e' \in E \setminus \{e\}$ has $|e' \setminus S| \ge 2$ (weight $\ge (k - 2)a + 2b$). Every $f \in H \setminus E$ has $|f \setminus S| \ge |f| - (k - 1) \ge 2$, so $w_g(f) = |f|a + |f \setminus S|(b - a) \ge (k + 1)a + 2(b - a) = (k - 1)a + 2b > (k - 1)a + b$.
\end{itemize}
If $k = 1$, then $q = n - m$ and $m + mq = n + (m - 1)q \ge n$; since $m \ge 2$, equality forces $q = 0$ and $E = \Sn$.

Now assume $k \ge 2$. For any incident pair $v \in e \in E$, there are $k - 1$ subsets of $e$ of size $k - 1$ containing $v$. Each of the $t_v - 1$ other edges through $v$ covers at most one (the union of two is $e$), leaving at least $\max(0, k - t_v)$ private $(k - 1)$-subsets of $e$ through $v$. Summing over $v \in e \in E$ counts each private subset $k - 1$ times:
\begin{equation}\label{eq:double-count}
  (k - 1) L \ge \sum_{v : t_v > 0} t_v \max(0, k - t_v).
\end{equation}
For every integer $t \ge 1$,
\begin{equation}\label{eq:alg-bound}
  \frac{t}{k} + \frac{t \max(0, k - t)}{k - 1} \ge 1,
\end{equation}
with equality if and only if $t = k$. Indeed, $t = k$ gives $1$; $t > k$ gives $t/k \ge 1 + 1/k$; and for $1 \le t < k$,
\[
  \frac{t}{k} + \frac{t(k - t)}{k - 1} - 1
  = \frac{1}{k} + \frac{(t - 1)\bigl(k(k - t) - 1\bigr)}{k(k - 1)} \ge \frac{1}{k} > 0,
\]
since $t - 1 \ge 0$ and $k(k - t) - 1 \ge k - 1 \ge 1$. Dividing~\eqref{eq:double-count} by $k - 1$, using $m = \frac{1}{k}\sum_{v : t_v > 0} t_v$, summing~\eqref{eq:alg-bound} over active vertices, and adding $mq$ yields
\[
  n \ge |Z(H, d, g) \cap W_{d - 1}| \ge m + mq + L \ge n + (m - 1)q \ge n.
\]
As $m \ge 2$, every inequality is tight: $q = 0$, $t_v = k$ for all $v \in [n]$, $m = n$, $L = 0$, and \emph{only members of $E$ isolate $H$ on layer $d - 1$}.

\emph{Step 3: Exchange-neighbor exhaustion.}
Fix $e \in E$ ($k \ge 2$). Since $L = 0$, each $e \setminus \{x\}$ ($x \in e$) lies in an \emph{exchange neighbor} $h_x = (e \setminus \{x\}) \cup \{y_x\} \in E \setminus \{e\}$ ($y_x \notin e$). These $k$ edges are distinct (if $h_x = h_z$ for $x \ne z$, then $e \subseteq h_x$). For any $v \in e$, $e$ and $\{h_x : x \in e \setminus \{v\}\}$ give $k = t_v$ distinct edges through $v$, exhausting every edge of $E$ through $v$; varying $v \in e$ shows $\{h_x : x \in e\}$ exhausts every edge of $E \setminus \{e\}$ intersecting $e$.

Hence every $y \in [n] \setminus e$ equals $y_x$ for some $x \in e$. Otherwise $S := e \cup \{y\} \in W_{d - 1}$ (even when $k = n - 1$, $S = [n]$) contains no $f \in E \setminus \{e\}$ (any such $f$ would have $|f \cap e| = k - 1 \ge 1$, forcing $f = h_x$ and $y = y_x$), so $S$ isolates $e$ at weight $ka$, contradiction.
\emph{Case $k \ge 3$:} for distinct $x, z \in e$, pick $v \in e \setminus \{x, z\}$. Both $h_x$ and $h_z$ contain $v$, so applying exhaustion at $h_x$ gives $|h_x \cap h_z| = k - 1$. Since $h_x \cap h_z \cap e = e \setminus \{x, z\}$ has size $k - 2$, we get $y_x = y_z$. Thus $|[n] \setminus e| = 1$, $k = n - 1$, $m = n$, and $E = \coSn$.
\emph{Case $k = 2$:} every outside vertex equals $y_x$ for one of two $x \in e$, so $|[n] \setminus e| \le 2$ and $n \in \{3, 4\}$. As $E$ is a $2$-regular simple graph on $[n]$, $E$ is $K_3 = \overline{S}_3$ ($n = 3$) or $C_4$ ($n = 4$).

\emph{Step 4: Exclusion of larger minimal edges.}
For $E \in \{\Sn, \coSn, C_4\}$, every subset of $[n]$ of size $> k$ contains an edge of $E$ (trivially for $k = 1$ or $n - 1$, and because $\alpha(C_4) = 2$ for $k = 2, n = 4$). Since $H$ is a clutter, $H \setminus E = \emptyset$ and $H = E \in \mathcal{E}_n$.
\end{proof}

\section{Universal Conditioning Improvement and Computational Census}
\label{sec:conditioning}

\begin{proof}[Proof of Proposition~\ref{prop:strict-lower}]
Fix $n, d \ge 2$, nonempty $H \subseteq 2^{[n]}$, and strictly increasing $g : [d] \to (0, \infty)$; replace $H$ by $\minE(H)$ via Lemma~\ref{lem:min-edges}. Let $a(w, u)$ be the Section~\ref{sec:prelims} charge from $\mathcal{U}$ to $Z_1(H, d, g)$, and split by $H$ at $1^n$:
\begin{itemize}[leftmargin=1.3em, itemsep=1pt, topsep=1pt]
  \item \emph{Case~1 ($1^n \notin Z_1(H, d, g)$):} $Z(H, d, g) \cap X = Z_1(H, d, g)$, so Proposition~\ref{prop:fh-layer1} gives $|Z(H, d, g) \cap X| \ge n(d - 1)^{n - 1}$.
  \item \emph{Case~2 ($1^n \in Z_1(H, d, g)$, unique minimum edge $e \in H$, $|e| \ge n - 1$):} since $w_g(f) = |f|g(1)$ at $1^n$, $e$ is uniquely smallest; any $f \in H \setminus \{e\}$ would have $|f| \ge n$, forcing $f = [n] \supseteq e$, contradicting the clutter property. Thus $H = \{e\}$, every $x \in X$ isolates $H$, and $\mathcal{U} \subseteq X$ gives $|Z(H, d, g) \cap X| = |X| \ge |\mathcal{U}| = n(d - 1)^{n - 1}$.
  \item \emph{Case~3 ($1^n \in Z_1(H, d, g)$, unique minimum edge $e \in H$, $|e| \le n - 2$):} suppose $a(w, 1^n) > 0$ for some $w \in \mathcal{U}$ with unique $1$-coordinate $i$. By charging property~(iii), $1^n = w - \chi_S$ for some $S \subseteq e \setminus \{i\}$. Because $|e \cup \{i\}| \le n - 1$, some $j \notin e \cup \{i\}$ has $w_j \ge 2$, giving $(w - \chi_S)_j = w_j \ge 2 \ne 1$, contradiction. Hence $a(w, 1^n) = 0$ for all $w \in \mathcal{U}$, so all charge lands in $Z(H, d, g) \cap X$: $|Z(H, d, g) \cap X| \ge \sum_{u \in Z(H, d, g) \cap X}\sum_{w \in \mathcal{U}} a(w, u) = \sum_{w \in \mathcal{U}}\sum_u a(w, u) \ge |\mathcal{U}|$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:singleton-sharp} and Theorem~\ref{thm:conditioning}]
A vector $w \in W_1$ isolates $\Sn$ if and only if $w \in \mathcal{U}$. Since $n, d \ge 2$, $1^n \notin \mathcal{U} \subseteq X \subsetneq W_1$, giving $|Z_1(\Sn, d, g)| = |Z(\Sn, d, g) \cap X| = |\mathcal{U}| = n(d - 1)^{n - 1}$ (Lemma~\ref{lem:singleton-sharp}). Next, $|W_1| = d^n - (d - 1)^n$, $|X| = |W_1| - 1$, and $\mathcal{U} \subseteq X$ gives $|X| \ge n(d - 1)^{n - 1} > 0$. By Lemma~\ref{lem:singleton-sharp} and Proposition~\ref{prop:strict-lower}, $|Z_1(\Sn, d, g)| \cdot |X| = n(d - 1)^{n - 1}|X| < n(d - 1)^{n - 1}(|X| + 1) \le |Z(H, d, g) \cap X| \cdot |W_1|$, proving~\eqref{eq:cond-strict}; dividing by $|X| \cdot |W_1| > 0$ yields the worst-case probability bound.
\end{proof}

\subsection{Exhaustive Clutter Census and Conditioning Gains}
\label{sec:computation}

Our hermetic script \texttt{compute.py} checks all $D(n) - 1$ nonempty Dedekind clutters~\cite{oeisA000372} across $\val{total_sweep_profiles}$ score profiles: $(1, 2)$, $(1, 100)$, $(5, 6)$ for $n \in \{2, 3, 4, 5\}$, plus $(1, 2, 3)$ and $(1, 5, 6, 99)$ for $n \in \{2, 3, 4\}$. Every sweep confirms score-invariance at the extremal floor, with labeled extremal counts $\val{extremal_labeled_n2}$, $\val{extremal_labeled_n3}$, $\val{extremal_labeled_n4}$, and $\val{extremal_labeled_n5}$ for $n = 2, 3, 4, 5$ (Table~\ref{tab:census}, Figure~\ref{fig:spectrum}).

\begin{table}[htbp]\papertablefit{1}
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$(n, d)$ & Score $g$ & $D(n)-1$ & Ext. & Floor $B$ & $B_+$ & Gap $\Delta$ \\
\midrule
$(2, 2)$ & $(1, 2)$       & $\val{dedekind_nonempty_n2}$ & $\val{extremal_labeled_n2}$ & $\val{iso_floor_n2_d2}$ & $\val{nonext_min_n2_d2}$ & $+\val{nonext_gap_n2_d2}$ \\
$(3, 2)$ & $(1, 2)$       & $\val{dedekind_nonempty_n3}$ & $\val{extremal_labeled_n3}$ & $\val{iso_floor_n3_d2}$ & $\val{nonext_min_n3_d2}$ & $+\val{nonext_gap_n3_d2}$ \\
$(4, 2)$ & $(1, 2)$       & $\val{dedekind_nonempty_n4}$ & $\val{extremal_labeled_n4}$ & $\val{iso_floor_n4_d2}$ & $\val{nonext_min_n4_d2}$ & $+\val{nonext_gap_n4_d2}$ \\
$(4, 3)$ & $(1, 2, 3)$    & $\val{dedekind_nonempty_n4}$ & $\val{extremal_labeled_n4}$ & $\val{iso_floor_n4_d3}$ & $\val{nonext_min_n4_d3}$ & $+\val{nonext_gap_n4_d3}$ \\
$(4, 4)$ & $(1,5,6,99)$   & $\val{dedekind_nonempty_n4}$ & $\val{extremal_labeled_n4}$ & $\val{iso_floor_n4_d4}$ & $\val{nonext_min_n4_d4}$ & $+\val{nonext_gap_n4_d4}$ \\
$(5, 2)$ & $(1, 2)$       & $\val{dedekind_nonempty_n5}$ & $\val{extremal_labeled_n5}$ & $\val{iso_floor_n5_d2}$ & $\val{nonext_min_n5_d2}$ & $+\val{nonext_gap_n5_d2}$ \\
\bottomrule
\end{tabular}
\caption{Exhaustive clutter census from \texttt{compute.py}: nonempty clutters $D(n)-1$, labeled extremals, floor $B = n\sum_{j=0}^{d-1} j^{n-1}$, next count $B_+$, and gap $\Delta = B_+ - B$.}
\label{tab:census}
\end{table}

\begin{figure}[tbp]
\centering
\includegraphics[width=0.80\textwidth]{figures/fig_extremal_spectrum.png}
\caption{Isolating-count spectrum from exhaustive clutter enumeration: (a)~all $\val{dedekind_nonempty_n4}$ nonempty clutters at $(n, d) = (4, 3)$, $g = (1, 2, 3)$, floor $\val{iso_floor_n4_d3}$ attained by $\val{extremal_labeled_n4}$ labeled extremals ($S_4, \overline{S}_4, 3 \times C_4$); (b)~all $\val{dedekind_nonempty_n5}$ nonempty clutters at $(n, d) = (5, 2)$, $g = (1, 2)$, floor $\val{iso_floor_n5_d2}$ attained uniquely by $S_5, \overline{S}_5$ (the non-extremal histogram depends on $g$).}
\label{fig:spectrum}
\end{figure}

Table~\ref{tab:cond} and Figure~\ref{fig:cond} quantify the conditioning gain from $W_1$ to $X = W_1 \setminus \{1^n\}$. At $n = 2$, removing $1^n$ raises worst-case probability to $100\%$ for every $d \ge 2$ ($+\val{rel_gain_pct_n2_d2}\%$ at $d = 2$, $+\val{rel_gain_pct_n2_d3}\%$ at $d = 3$), since every $w \in X \subseteq [d]^2$ has distinct coordinates and isolates every nonempty clutter.

\begin{table}[htbp]\papertablefit{2}
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$(n, d)$ & $n(d-1)^{n-1}$ & $|W_1|$ & $|X|$ & $p_{W_1}$\% & $p_X$\% & $1/|X|$ \\
\midrule
$(2, 2)$ & $\val{num_n2_d2}$ & $\val{w1_n2_d2}$ & $\val{x_n2_d2}$ & $\val{pw1_pct_n2_d2}$ & $\val{px_pct_n2_d2}$ & $+\val{rel_gain_pct_n2_d2}\%$ \\
$(2, 3)$ & $\val{num_n2_d3}$ & $\val{w1_n2_d3}$ & $\val{x_n2_d3}$ & $\val{pw1_pct_n2_d3}$ & $\val{px_pct_n2_d3}$ & $+\val{rel_gain_pct_n2_d3}\%$ \\
$(3, 2)$ & $\val{num_n3_d2}$ & $\val{w1_n3_d2}$ & $\val{x_n3_d2}$ & $\val{pw1_pct_n3_d2}$ & $\val{px_pct_n3_d2}$ & $+\val{rel_gain_pct_n3_d2}\%$ \\
$(3, 3)$ & $\val{num_n3_d3}$ & $\val{w1_n3_d3}$ & $\val{x_n3_d3}$ & $\val{pw1_pct_n3_d3}$ & $\val{px_pct_n3_d3}$ & $+\val{rel_gain_pct_n3_d3}\%$ \\
$(4, 2)$ & $\val{num_n4_d2}$ & $\val{w1_n4_d2}$ & $\val{x_n4_d2}$ & $\val{pw1_pct_n4_d2}$ & $\val{px_pct_n4_d2}$ & $+\val{rel_gain_pct_n4_d2}\%$ \\
$(4, 3)$ & $\val{num_n4_d3}$ & $\val{w1_n4_d3}$ & $\val{x_n4_d3}$ & $\val{pw1_pct_n4_d3}$ & $\val{px_pct_n4_d3}$ & $+\val{rel_gain_pct_n4_d3}\%$ \\
$(4, 4)$ & $\val{num_n4_d4}$ & $\val{w1_n4_d4}$ & $\val{x_n4_d4}$ & $\val{pw1_pct_n4_d4}$ & $\val{px_pct_n4_d4}$ & $+\val{rel_gain_pct_n4_d4}\%$ \\
$(5, 2)$ & $\val{num_n5_d2}$ & $\val{w1_n5_d2}$ & $\val{x_n5_d2}$ & $\val{pw1_pct_n5_d2}$ & $\val{px_pct_n5_d2}$ & $+\val{rel_gain_pct_n5_d2}\%$ \\
\bottomrule
\end{tabular}
\caption{Worst-case isolation probabilities on $W_1$ versus $X = W_1 \setminus \{1^n\}$. Exact counts define $p_{W_1} = n(d-1)^{n-1}/|W_1|$, $p_X = n(d-1)^{n-1}/|X|$, and gain $1/|X|$; displayed two-decimal percentages are exact downward floors $\lfloor 10^4 r \rfloor / 100$ from \texttt{compute.py} (never rounded upward).}
\label{tab:cond}
\end{table}

\begin{figure}[tbp]
\centering
\includegraphics[width=0.80\textwidth]{figures/fig_conditioning_gain.png}
\caption{Conditioning proof split and scaling: (a)~in Cases~1 and~3 ($1^n$ ties, or unique minimum edge $|e| \le n-2$), all original Faber--Harris charge $a(w, u)$, totaling at least $n(d-1)^{n-1}$ units, lands in $Z(H, d, g) \cap X$, whereas in Case~2 ($|e| \ge n-1$, so $\minE(H) = \{e\}$), direct counting on $\mathcal{U} \subseteq X$ (unit self-charge) replaces $a$, since Case~I charge can hit $1^2$ (e.g.\ $n = 2$, $w = (1, 2)$, $H = \{\{2\}\}$); (b)~exact relative gain $1/|X| = 1/(d^n - (d-1)^n - 1)$ for $n \in \{2,\dots,6\}$, $d \in \{2, 3, 4\}$.}
\label{fig:cond}
\end{figure}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Isolation\penalty5000{}Extremals} ($8$ audited declarations in the sealed snapshot) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 8/8 exact (automated check only). Witness module (Sanity.lean via IsolationExtremals/receipt.json): 8 of 8 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Lean~4 definitions and theorem signatures ($14$ definitions, $8$ theorem signatures) extracted from the pinned sources, $8$ of $8$ selected binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1604-07035-faber-harris-isolation-extremals}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}22-\allowbreak{}000004}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:classification}: All-$d$, General-Weight Equality Classification & Lean Kernel & \texttt{Isolation\allowbreak{}Extremals.\allowbreak{}isolation\_\allowbreak{}equality\_\allowbreak{}classification} \\
Proposition~\ref{prop:extremals}: All-$d$ Extremality of $\Sn$, $\coSn$, and $C_4$ & Lean Kernel & \texttt{Isolation\allowbreak{}Extremals.\allowbreak{}extremal\allowbreak{}Clutters\_\allowbreak{}attain\_\allowbreak{}bound} \\
Proposition~\ref{prop:strict-lower}: Universal Isolation Lower Bound on $X$ & Lean Kernel & \texttt{Isolation\allowbreak{}Extremals.\allowbreak{}strict\allowbreak{}Layer\allowbreak{}One\_\allowbreak{}isolation\_\allowbreak{}lower\_\allowbreak{}bound} \\
Theorem~\ref{thm:conditioning}: Affirmative Resolution of Faber--Harris \S7(3) & Lean Kernel & \texttt{Isolation\allowbreak{}Extremals.\allowbreak{}strict\allowbreak{}Layer\allowbreak{}One\_\allowbreak{}improves\_\allowbreak{}conditioning} \\
Lemma~\ref{lem:min-edges}: Minimal-Edge Reduction & Lean Kernel & \texttt{Isolation\allowbreak{}Extremals.\allowbreak{}isolating\allowbreak{}Set\_\allowbreak{}min\allowbreak{}Edges} \\
Proposition~\ref{prop:fh-layer1}: Faber--Harris Layer-One Bound & Lean Kernel & \texttt{Isolation\allowbreak{}Extremals.\allowbreak{}faber\_\allowbreak{}harris\_\allowbreak{}layer\allowbreak{}One\_\allowbreak{}bound} \\
Proposition~\ref{prop:fh-total}: Faber--Harris Total Bound & Lean Kernel & \texttt{Isolation\allowbreak{}Extremals.\allowbreak{}faber\_\allowbreak{}harris\_\allowbreak{}total\_\allowbreak{}bound} \\
Lemma~\ref{lem:singleton-sharp}: Sharpness on the Singleton Clutter & Lean Kernel & \texttt{Isolation\allowbreak{}Extremals.\allowbreak{}singleton\_\allowbreak{}attains\_\allowbreak{}layer\allowbreak{}One\_\allowbreak{}and\_\allowbreak{}strict\allowbreak{}Layer\allowbreak{}One} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Prior Work, Scope Limits, and Open Problems}
\label{sec:prior}

The case $d = 2$ with weights $\{1, 2\}$ of our classification is Faber and Streib's~\cite{faberstreib2016} (Main Theorem, p.~1), and the bounds~\eqref{eq:fh-layer1}--\eqref{eq:fh-total} are Faber and Harris's~\cite{faberharris2026} (Theorems~1 and~5, \S\S4--5). The general case can be deduced from published statements, for a clutter $H$ as follows. Equality in~\eqref{eq:fh-total} leaves $n$ isolating vectors in $\{d - 1, d\}^n$ by~\cite{faberharris2026} (Theorem~5, \S5), and these include all special isolating weights of the smallest edges by~\cite{faberharris2017} (Proposition~4.2). By~\cite{faberstreib2016} (Lemma~1, Theorems~2 and~7 with their proofs) there are more than $n$ of these unless $H$ is $\Sn$, $\coSn$, or $C_4$; the converse is Observation~2.1 of~\cite{faberharris2017} and the count for $C_4$. Our proof in Section~\ref{sec:classification} is direct. In~\cite{faberharris2017}, Faber and Harris computed general-score singleton and co-singleton counts (Observation~2.1), recorded layer reduction (Proposition~2.6), analyzed binary special isolating weights via single-element swaps (Propositions~4.2--4.3), and posed the \S7(3) conditioning question. For matroid bases, Billera, Jia, and Reiner~\cite{billera2009} (Proposition~2.1, Definition~2.3, Theorem~3.1) directly recover $|Z(C_4, d, g)| = [d(d-1)]^2$ via $U_{1,2} \oplus U_{1,2}$. Theorem~\ref{thm:conditioning} answers~\cite{faberharris2017} (\S7(3)) while separating its prose question from the typos in Remark~\ref{rem:printed-defects}.

We read the open-access arXiv full texts of~\cite{faberstreib2016}, \cite{faberharris2017} (PDF and \texttt{isolation7.tex}), and~\cite{faberharris2026} (PDF and \texttt{main.tex}) directly, read \href{https://arxiv.org/abs/math/0606646v4}{\nolinkurl{arXiv:math/0606646v4}} of~\cite{billera2009} (pp.~1--10), and verified~\cite{oeisA000372} live. Metadata and zbMATH summaries of~\cite{mulmuley1987} and~\cite{chari1995} were verified; their paywalled publisher PDFs and the paywalled journal printings of~\cite{billera2009} (\emph{European J.\ Combin.}~30(8):1727--1757, 2009) and~\cite{faberharris2017} (\emph{J.\ Comb.}~9(3):447--468, 2018) were not read directly. Our logged prior-work searches found no source that states the all-$d$/general-$g$ classification or $C_4$'s all-$d$ extremality, and none that proves the \S7(3) conditioning gain.

Three open boundaries remain:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=1.5em, itemsep=1pt, topsep=1pt]
  \item \textbf{Edge offsets and vertex-dependent scores.} For a nonempty clutter $H$ with edge cost $f(e) + \sum_{i \in e} g_i(w_i)$ (arbitrary real edge offsets $f(e)$ and strictly increasing vertex-dependent scores $g_i : [d] \to (0, \infty)$), determining which clutters and objectives attain~\eqref{eq:fh-total} remains open, including the separate subcases of common scores with offsets or zero offsets with vertex-dependent scores (on non-clutters, arbitrary offsets break minimal-edge reduction).
  \item \textbf{Global maximin restriction $X^*(n, d)$.} Theorem~\ref{thm:conditioning} improves on $W_1$ via $X = W_1 \setminus \{1^n\}$ without asserting global optimality for general parameters (at $n = 2$, $X$ already attains probability $1$ for all $d \ge 2$). For $n, d \ge 3$, whether $X_{1,d} := \{w \in [d]^n : \min w = 1,\, \max w = d\}$ or a smaller universal subset maximizes $\min_{H, g} |Z(H, d, g) \cap X|/|X|$ remains open.
  \item \textbf{Sharp spectral gap $\Delta(n, d, g)$.} Table~\ref{tab:census} records gaps $+\val{nonext_gap_n2_d2}$ at $(2, 2)$, $+\val{nonext_gap_n3_d2}$ at $(3, 2)$, $+\val{nonext_gap_n4_d2}$ at $(4, 2)$, $+\val{nonext_gap_n4_d3}$ at $(4, 3)$, $+\val{nonext_gap_n4_d4}$ at $(4, 4)$, and $+\val{nonext_gap_n5_d2}$ at $(5, 2)$. Characterizing the second-smallest isolating count for general $(n, d)$, either for fixed $g$ or minimized over strictly increasing $g > 0$, remains open.
\end{enumerate}

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}
\label{sec:repro}

\begin{sloppypar}
{\raggedright The preprint, \texttt{compute.py}, and the figure scripts are available at \url{https://mathdiscoveries.org/results/arxiv-1604-07035-faber-harris-isolation-extremals}.\par}
\noindent The standalone pure-kernel Lean~4/Mathlib (\texttt{v4.35.0}) library \texttt{Isolation\penalty5000{}Extremals} proves all $8$ of $8$ compared theorems in \texttt{Challenge.lean} and \texttt{Solution.lean} unconditionally ($4$ of $4$ original tracked main results, consisting of two main theorems and two accompanying propositions, plus $4$ of $4$ supporting results; $14$ audited definitions, $8$ hypothesis-satisfiability witnesses, and $28$ affirmative/negative tests in \texttt{Sanity.lean}; zero \texttt{sorry} outside \texttt{Challenge.lean}; zero \texttt{native\_\allowbreak{}decide}; standard axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and \texttt{Quot.sound} only; zero external Lean barriers). Rebuilding numerical checks and Lean proofs requires:
\end{sloppypar}
\begin{quote}\raggedright\footnotesize\ttfamily
python3 compute.py\\
lake build Challenge IsolationExtremals
\end{quote}

Generated and checked by AI systems. This manuscript, its scripts, figures, and companion Lean~4 library were produced and checked by AI systems; statement fidelity was reviewed by independent AI systems (local kernel and specification checks only; no independent Palomar Comparator replay is recorded). No human mathematician has yet refereed the proof.

\datesbox{December 2026}{December 28, 2026}

\end{document}